\RequirePackage{iftex}
\ifPDFTeX
  \pdfoutput=1
  \input glyphtounicode
\fi
\documentclass[justified,notoc,twoside,nobib,nofonts]{tufte-handout}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage[english]{babel}
\ifPDFTeX
  \usepackage[tracking]{microtype}
\else
  \usepackage{microtype}
\fi
\usepackage{amsmath,amssymb,mathtools}
\usepackage{amsthm,thmtools,thm-restate}
\usepackage[nomath,oldstylenums,nott]{kpfonts}

\DeclareTextFontCommand{\texttt}{\ttfamily\upshape}
\edef\KPbodyfamily{\rmdefault}
\renewcommand{\rmdefault}{zpltlf}
\usepackage{newpxmath}
\let\rmdefault\KPbodyfamily

\newcommand{\PaperHeading}{%
  \fontencoding{T1}\fontfamily{jkposn}%
  \fontseries{m}\fontshape{n}\selectfont}
\titleformat{\section}[hang]
  {\PaperHeading\fontsize{15}{18}\selectfont}
  {\thesection}{1em}{}
\titleformat{\subsection}[hang]
  {\PaperHeading\fontsize{13}{16}\selectfont}
  {\thesubsection}{1em}{}
\titleformat{\paragraph}[runin]
  {\PaperHeading}{\theparagraph}{1em}{}
\usepackage{etoolbox}
\makeatletter
\patchcmd{\maketitle}{\LARGE\itshape\@title}
  {\PaperHeading\fontsize{22}{26}\selectfont\raggedright\@title}
  {}{\PackageError{z3xz3-colouring}{Title font patch failed}{}}
\patchcmd{\maketitle}{\@@author\@@date}{\@@date}
  {}{\PackageError{z3xz3-colouring}{Author block patch failed}{}}
\makeatother
\usepackage{booktabs,enumitem,needspace,tikz}
\usetikzlibrary{arrows.meta,positioning,calc,decorations.markings}
\tikzset{
  gedge/.style={line width=.65pt},
  dirarc/.style={gedge,postaction={decorate},
    decoration={markings,mark=at position .54 with {\arrow{Stealth[length=3.4pt,width=3.0pt]}}}},
  vtx/.style={circle,draw,fill=black,inner sep=1.35pt},
  svtx/.style={rectangle,draw,fill=white,line width=.65pt,minimum size=4.6pt,inner sep=0pt},
  elbl/.style={font=\footnotesize,inner sep=1.5pt},
  plbl/.style={font=\footnotesize}
}

\usepackage[numbers,square]{natbib}
\usepackage{xurl,hyperref,cleveref}
\AtBeginDocument{\fontsize{12}{15}\selectfont}
\declaretheorem[name=Theorem,numberwithin=section]{theorem}

\declaretheorem[name=Lemma,sibling=theorem]{lemma}
\declaretheorem[name=Corollary,sibling=theorem]{corollary}
\declaretheorem[name=Conjecture,numbered=no]{conjecturenn}

\declaretheorem[name=Remark,sibling=theorem,style=remark]{remark}
\AtBeginDocument{%
  }
\setlist[enumerate]{label=\textup{(\roman*)},leftmargin=*,itemsep=2pt,topsep=4pt}
\setcitestyle{numbers,square}
\crefname{theorem}{Theorem}{Theorems}
\crefname{proposition}{Proposition}{Propositions}
\crefname{lemma}{Lemma}{Lemmas}
\crefname{corollary}{Corollary}{Corollaries}
\crefname{definition}{Definition}{Definitions}
\crefname{remark}{Remark}{Remarks}
\crefname{figure}{Figure}{Figures}
\crefname{table}{Table}{Tables}
\crefname{section}{Section}{Sections}
\crefname{subsection}{Section}{Sections}
\setcaptionfont{\normalfont\footnotesize\raggedright}

\makeatletter
\newcommand{\bothcite}[2][0cm]{%
  \citep{#2}\sidenote[][#1]{\raggedright\csname paper@#2\endcsname}%
  \@gp@cite@space}
\def\@gp@cite@space{\@ifnextchar.{\@gp@cite@halfspace}{\@gp@cite@comma}}
\def\@gp@cite@comma{\@ifnextchar,{\@gp@cite@halfspace}{\@gp@cite@semicolon}}
\def\@gp@cite@semicolon{\@ifnextchar;{\@gp@cite@halfspace}{\@gp@cite@colon}}
\def\@gp@cite@colon{\@ifnextchar:{\@gp@cite@halfspace}{\@gp@cite@exclamation}}
\def\@gp@cite@exclamation{\@ifnextchar!{\@gp@cite@halfspace}{\@gp@cite@question}}
\def\@gp@cite@question{\@ifnextchar?{\@gp@cite@halfspace}{\@gp@cite@openparen}}
\def\@gp@cite@openparen{\@ifnextchar({\@gp@cite@halfspace}{\@gp@cite@closeparen}}
\def\@gp@cite@closeparen{\@ifnextchar){\@gp@cite@halfspace}{\@gp@cite@bracket}}
\def\@gp@cite@bracket{\@ifnextchar]{\@gp@cite@halfspace}{\@gp@cite@normalspace}}
\def\@gp@cite@halfspace{\nobreak\hskip.5\fontdimen2\font\relax}
\def\@gp@cite@normalspace{\nobreak\space}

\newbox\@gp@marginoverlay
\newdimen\@gp@obht
\newdimen\@gp@obdp
\def\@addmarginpar{\@next\@marbox\@currlist{\@cons\@freelist\@marbox
    \@cons\@freelist\@currbox}\@latexbug\@tempcnta\@ne
    \if@twocolumn
        \if@firstcolumn \@tempcnta\m@ne \fi
    \else
      \if@mparswitch
         \ifodd\c@page \else\@tempcnta\m@ne \fi
      \fi
      \if@reversemargin \@tempcnta -\@tempcnta \fi
    \fi
    \ifnum\@tempcnta <\z@  \global\setbox\@marbox\box\@currbox \fi
    \@tempdima\@mparbottom
    \advance\@tempdima -\@pageht
    \advance\@tempdima\ht\@marbox
    \ifdim\@tempdima >\z@
      \@latex@warning@no@line {Marginpar on page \thepage\space moved}%
    \else
      \@tempdima\z@
    \fi
    \global\@mparbottom\@pageht
    \global\advance\@mparbottom\@tempdima
    \global\advance\@mparbottom\dp\@marbox
    \global\advance\@mparbottom\marginparpush
    \advance\@tempdima -\ht\@marbox
    \global\setbox \@marbox
                   \vbox {\vskip \@tempdima
                          \box \@marbox}%
    \global \ht\@marbox \z@
    \global \dp\@marbox \z@
    \global\setbox\@gp@marginoverlay=\vbox{%
      \offinterlineskip
      \ifvoid\@gp@marginoverlay\else\unvbox\@gp@marginoverlay\fi
      \vbox to\z@{%
        \vskip\@pageht
        \hb@xt@\columnwidth{%
          \ifnum\@tempcnta >\z@
            \hskip\columnwidth \hskip\marginparsep
          \else
            \hskip-\marginparsep \hskip-\marginparwidth
          \fi
          \box\@marbox \hss}%
        \vss}%
    }%
    \kern -\@pagedp
    \nointerlineskip
    \hbox{\vrule \@height\z@ \@width\z@ \@depth\@pagedp}}

\newdimen\@gp@topht
\pretocmd{\@cflt}{\@gp@obht=\ht\@outputbox \advance\@gp@obht\dp\@outputbox}{}%
  {\PackageError{z3xz3-colouring}{Top-float height pre-patch failed}{}}
\apptocmd{\@cflt}{\@gp@topht=\ht\@outputbox \advance\@gp@topht\dp\@outputbox
  \advance\@gp@topht-\@gp@obht}{}%
  {\PackageError{z3xz3-colouring}{Top-float height post-patch failed}{}}
\pretocmd{\@makecol}{\@gp@topht=\z@}{}%
  {\PackageError{z3xz3-colouring}{Margin overlay reset failed}{}}
\apptocmd{\@makecol}{%
  \ifvoid\@gp@marginoverlay\else
    \@gp@obht=\ht\@outputbox
    \@gp@obdp=\dp\@outputbox
    \setbox\@outputbox=\vbox to\@gp@obht{%
      \box\@outputbox
      \nointerlineskip
      \kern-\@gp@obht
      \kern-\@gp@obdp
      \ifPDFTeX\pdfliteral{q Q}\fi
      \vskip\@gp@topht
      \box\@gp@marginoverlay
      \vss
    }%
  \fi
}{}{\PackageError{z3xz3-colouring}{Margin overlay patch failed}{}}
\makeatother

\newcommand{\Z}{\mathbb{Z}}
\newcommand{\AG}{\mathrm{AG}}
\newcommand{\PG}{\mathrm{PG}}
\newcommand{\GL}{\mathrm{GL}}
\newcommand{\GP}{\mathrm{GP}}
\newcommand{\Vord}{V_{\mathrm{ord}}}
\newcommand{\Vspec}{V_{\mathrm{spec}}}
\newcommand{\Mconf}{\mathcal{M}}

\makeatletter
\newcount\@gp@parno
\newcount\@gp@maxpar
\newcount\@gp@oldnpar
\newcount\@gp@gen
\newcount\@gp@minwide \@gp@minwide=3000
\newcount\@gp@ratio
\newcount\@gp@i \newcount\@gp@j \newcount\@gp@s
\newcount\@gp@sum
\newcount\@gp@level
\newdimen\@gp@overhang
\newbox\@gp@ibox
\newif\if@gp@adaptive
\newif\if@gp@mainpar
\newif\if@gp@widebase
\newif\if@gp@wantwide
\newif\if@gp@openpar
\newcommand{\gpheadshift}{\ifdim\@mparbottom>\z@\hskip\@gp@overhang\fi}
\newcommand{\narrowmeasure}{\par\global\@gp@adaptivefalse}
\newcommand{\adaptivemeasure}{\par\global\@gp@adaptivetrue}
\newcommand{\@gp@setgen}[1]{\global\@gp@gen=#1\relax}
\newcommand{\@gp@npar}[1]{\global\@gp@oldnpar=#1\relax}
\newcommand{\@gp@flag}[1]{\global\@namedef{@gp@np@#1}{}}
\newcommand{\@gp@pn}[1]{\global\@namedef{@gp@pn@#1}{}}
\newcommand{\@gp@pb}[2]{\global\@namedef{@gp@pb@#1}{#2}%
  \ifnum#1>\@gp@maxpar \global\@gp@maxpar=#1\relax\fi}
\newcommand{\@gp@pe}[2]{\global\@namedef{@gp@pe@#1}{#2}}
\newcommand{\@gp@rec}[4]{%
  \global\@namedef{@gp@rw@#1}{#2}\global\@namedef{@gp@rb@#1}{#3}%
  \global\@namedef{@gp@rl@#1}{#4}%
  \ifnum#1>\@gp@maxpar \global\@gp@maxpar=#1\relax\fi}
\newcommand{\@gp@notehere}{%
  \if@filesw\immediate\write\@auxout{\string\@gp@flag{\the\@gp@parno}}\fi}
\newcommand{\@gp@notepage}{%
  \if@filesw\immediate\write\@auxout{\string\@gp@pn{\the\c@page}}\fi}
\AtBeginDocument{%
  \let\@gp@addmarginpar\@addmarginpar
  \def\@addmarginpar{\@gp@notepage\@gp@addmarginpar}}
\newcommand{\@gp@floatpage}{%
  \if@filesw\write\@auxout{\string\@gp@pn{\the\c@page}}\fi}
\apptocmd{\@floatboxreset}{\@gp@floatpage}{}%
  {\PackageError{graph-puzzles}{Adaptive measure: float patch failed}{}}
\newcommand{\@gp@noteup}[1]{%
  \begingroup
  \@tempdima=#1\relax
  \ifdim\@tempdima<\z@
    \@tempcnta=\@gp@parno
    \@whiledim\@tempdima<\z@\do{%
      \advance\@tempcnta\m@ne
      \ifnum\@tempcnta<\@ne \@tempdima=\z@
      \else
        \if@filesw\immediate\write\@auxout{\string\@gp@flag{\the\@tempcnta}}\fi
        \@tempcntb=\@ne
        \ifcsname @gp@rl@\the\@tempcnta\endcsname
          \@tempcntb=\csname @gp@rl@\the\@tempcnta\endcsname\relax
        \fi
        \ifnum\@tempcntb<\@ne \@tempcntb=\@ne \fi
        \advance\@tempdima\@tempcntb\baselineskip
      \fi}%
  \fi
  \endgroup}
\pretocmd{\@savemarbox}{\@gp@notehere}{}%
  {\PackageError{graph-puzzles}{Adaptive measure: margin note patch failed}{}}
\expandafter\pretocmd\csname\string\@footnotetext\endcsname{\@gp@noteup{#1}}{}%
  {\PackageError{graph-puzzles}{Adaptive measure: sidenote patch failed}{}}
\expandafter\pretocmd\csname\string\marginnote\endcsname{\@gp@noteup{#1}}{}%
  {\PackageError{graph-puzzles}{Adaptive measure: marginnote patch failed}{}}
\def\@textbottom{%
  \ifdim\@mparbottom>\z@ \vskip\z@\@plus.0001fil\@minus1fil
  \else \vskip\z@\@plus.0001fil \fi}
\newcommand{\@gp@scanpages}{%
  \@gp@i=\@ne
  \@whilenum\@gp@i<\numexpr\@gp@maxpar+1\relax\do{%
    \@ifundefined{@gp@pb@\the\@gp@i}{}{%
      \@tempcnta=\@nameuse{@gp@pb@\the\@gp@i}\relax
      \@tempcntb=\@tempcnta
      \@ifundefined{@gp@pe@\the\@gp@i}{%
        \@ifundefined{@gp@pb@\the\numexpr\@gp@i+1\relax}{}{%
          \@tempcntb=\@nameuse{@gp@pb@\the\numexpr\@gp@i+1\relax}\relax}%
      }{\@tempcntb=\@nameuse{@gp@pe@\the\@gp@i}\relax}%
      \ifnum\@tempcntb>\numexpr\@tempcnta+3\relax
        \@tempcntb=\numexpr\@tempcnta+3\relax
      \fi
      \@whilenum\@tempcnta<\numexpr\@tempcntb+1\relax\do{%
        \@ifundefined{@gp@pn@\the\@tempcnta}{}{%
          \global\@namedef{@gp@pt@\the\@gp@i}{}}%
        \advance\@tempcnta\@ne}}%
    \advance\@gp@i\@ne}}
\newcommand{\@gp@closerun}{%
  \ifnum\@gp@s>\z@
    \ifnum\@gp@sum<\numexpr\@gp@minwide-\ifnum\@gp@gen>\@ne 300\else 0\fi\relax
      \@gp@j=\@gp@s
      \@whilenum\@gp@j<\@gp@i\do{%
        \global\@namedef{@gp@sn@\the\@gp@j}{}\advance\@gp@j\@ne}%
    \fi
  \fi
  \@gp@s=\z@ \@gp@sum=\z@}
\newcommand{\@gp@scanruns}{%
  \@gp@i=\@ne \@gp@s=\z@ \@gp@sum=\z@
  \@whilenum\@gp@i<\numexpr\@gp@maxpar+1\relax\do{%
    \@tempswafalse
    \@ifundefined{@gp@np@\the\@gp@i}{}{\@tempswatrue}%
    \@ifundefined{@gp@pt@\the\@gp@i}{}{\@tempswatrue}%
    \@ifundefined{@gp@rb@\the\@gp@i}{}{%
      \ifnum\@nameuse{@gp@rb@\the\@gp@i}=\@ne \@tempswatrue\fi}%
    \ifnum\@gp@gen>\@ne
      \@ifundefined{@gp@rw@\the\@gp@i}{\@tempswatrue}{%
        \ifnum\@nameuse{@gp@rw@\the\@gp@i}=\z@ \@tempswatrue\fi}%
    \fi
    \if@tempswa
      \@gp@closerun
    \else
      \ifnum\@gp@s=\z@ \@gp@s=\@gp@i \fi
      \@ifundefined{@gp@rl@\the\@gp@i}{}{%
        \ifnum\@nameuse{@gp@rw@\the\@gp@i}=\@ne
          \advance\@gp@sum\numexpr\@nameuse{@gp@rl@\the\@gp@i}*\@gp@ratio\relax
        \else
          \advance\@gp@sum\numexpr\@nameuse{@gp@rl@\the\@gp@i}*100\relax
        \fi}%
    \fi
    \advance\@gp@i\@ne}%
  \@gp@closerun}
\AtBeginDocument{%
  \@gp@overhang=\dimexpr\marginparwidth+\marginparsep\relax
  \@gp@ratio=\numexpr\dimexpr\textwidth+\@gp@overhang\relax*100/\textwidth\relax
  \@gp@scanpages \@gp@scanruns
  \if@filesw
    \immediate\write\@auxout{\string\@gp@setgen{\ifnum\@gp@gen<\@ne 1\else 2\fi}}%
  \fi}
\AtEndDocument{%
  \if@filesw
    \immediate\write\@auxout{\string\@gp@npar{\the\@gp@parno}}%
    \ifnum\@gp@parno=\@gp@oldnpar\else
      \immediate\write\@auxout{\string\@gp@setgen{1}}%
    \fi
  \fi}
\AddToHook{cmd/section/before}{\global\@gp@adaptivetrue}
\AddToHook{para/before}{%
  \ifinner\@gp@mainparfalse\else
    \@gp@mainpartrue\global\advance\@gp@parno\@ne
  \fi}
\AddToHook{para/begin}{%
  \if@gp@mainpar
    \@gp@mainparfalse
    \@gp@wantwidefalse
    \gdef\@gp@bound{1}%
    \if@gp@adaptive
      \@gp@wantwidetrue
      \gdef\@gp@bound{0}%
      \ifnum\@gp@gen=\z@ \@gp@wantwidefalse \fi
      \@ifundefined{@gp@np@\the\@gp@parno}{}{\@gp@wantwidefalse}%
      \@ifundefined{@gp@pt@\the\@gp@parno}{}{\@gp@wantwidefalse}%
      \@ifundefined{@gp@sn@\the\@gp@parno}{}{\@gp@wantwidefalse}%
      \ifnum\@gp@gen>\@ne
        \@ifundefined{@gp@rw@\the\@gp@parno}{\@gp@wantwidefalse}{%
          \ifnum\@nameuse{@gp@rw@\the\@gp@parno}=\z@ \@gp@wantwidefalse\fi}%
      \fi
      \ifdim\dimexpr\pagetotal+3pt\relax<\@mparbottom
        \@gp@wantwidefalse \gdef\@gp@bound{1}%
      \fi
    \fi
    \xdef\@gp@cur{{\the\@gp@parno}{\if@gp@wantwide1\else0\fi}{\@gp@bound}}%
    \global\@gp@openpartrue
    \global\@gp@level=\currentgrouplevel
    \if@filesw
      \setbox\@gp@ibox\lastbox
      \edef\@gp@tmp{\write\@auxout{\string\@gp@pb{\the\@gp@parno}{\noexpand\the\c@page}}}%
      \@gp@tmp
      \ifvoid\@gp@ibox\else\box\@gp@ibox\fi
    \fi
    \if@gp@wantwide
      \if@gp@widebase\else
        \advance\hsize\@gp@overhang \advance\linewidth\@gp@overhang
        \@gp@widebasetrue
        \ifnum\parshape>\z@ \parshape\@ne\@totalleftmargin\linewidth \fi
      \fi
    \else
      \if@gp@widebase
        \advance\hsize-\@gp@overhang \advance\linewidth-\@gp@overhang
        \@gp@widebasefalse
        \ifnum\parshape>\z@ \parshape\@ne\@totalleftmargin\linewidth \fi
      \fi
    \fi
  \fi}
\AddToHook{para/end}{%
  \if@gp@openpar
    \ifnum\currentgrouplevel=\@gp@level
      \ifnum\lastnodetype>\m@ne
        \if@filesw
          \unskip
          \edef\@gp@tmp{\write\@auxout{\string\@gp@pe{\the\@gp@parno}{\noexpand\the\c@page}}}%
          \@gp@tmp
        \fi
      \fi
    \fi
  \fi}
\AddToHook{para/after}{%
  \ifinner\else
    \if@gp@openpar
      \global\@gp@openparfalse
      \if@filesw
        \edef\@gp@lines{\the\prevgraf}
        \immediate\write\@auxout{\string\@gp@rec\@gp@cur{\@gp@lines}}%
      \fi
    \fi
  \fi}
\makeatother
\expandafter\def\csname paper@Arc86\endcsname{%
  D.~Archdeacon.
  \emph{Coverings of graphs by cycles}.
  Congr. Numer. \textbf{53} (1986), 7--14.}
\expandafter\def\csname paper@FR94\endcsname{%
  G.~Fan and A.~Raspaud.
  \href{https://doi.org/10.1006/jctb.1994.1039}{%
    \emph{Fulkerson's Conjecture and circuit covers}}.
  J.~Combin. Theory Ser.~B \textbf{61}(1) (1994), 133--138.}
\expandafter\def\csname paper@HS04\endcsname{%
  F.~Holroyd and M.~\v{S}koviera.
  \href{https://doi.org/10.1016/j.jctb.2003.10.003}{%
    \emph{Colouring of cubic graphs by Steiner triple systems}}.
  J.~Combin. Theory Ser.~B \textbf{91}(1) (2004), 57--66.}
\expandafter\def\csname paper@KMP+09\endcsname{%
  D.~Kr\'al', E.~M\'a\v{c}ajov\'a, O.~Pangr\'ac, A.~Raspaud, J.-S.~Sereni and M.~\v{S}koviera.
  \href{https://doi.org/10.1016/j.ejc.2007.11.029}{%
    \emph{Projective, affine, and abelian colorings of cubic graphs}}.
  European J.~Combin. \textbf{30}(1) (2009), 53--69.}
\expandafter\def\csname paper@MRS05\endcsname{%
  E.~M\'a\v{c}ajov\'a, A.~Raspaud and M.~\v{S}koviera.
  \href{https://doi.org/10.1016/j.endm.2005.06.080}{%
    \emph{Abelian colourings of cubic graphs}}.
  Electron. Notes Discrete Math. \textbf{22} (2005), 333--339.}
\expandafter\def\csname paper@MS05\endcsname{%
  E.~M\'a\v{c}ajov\'a and M.~\v{S}koviera.
  \href{https://doi.org/10.1016/j.tcs.2005.09.034}{%
    \emph{Fano colourings of cubic graphs and the Fulkerson Conjecture}}.
  Theoret. Comput. Sci. \textbf{349}(1) (2005), 112--120.}
\expandafter\def\csname paper@MS09\endcsname{%
  E.~M\'a\v{c}ajov\'a and M.~\v{S}koviera.
  \href{https://doi.org/10.1016/j.endm.2009.07.039}{%
    \emph{On a conjecture of Fan and Raspaud}}.
  Electron. Notes Discrete Math. \textbf{34} (2009), 237--241.}
\expandafter\def\csname paper@MS14\endcsname{%
  E.~M\'a\v{c}ajov\'a and M.~\v{S}koviera.
  \href{https://doi.org/10.1007/s00493-014-2550-4}{%
    \emph{Sparsely intersecting perfect matchings in cubic graphs}}.
  Combinatorica \textbf{34}(1) (2014), 61--94.}
\expandafter\def\csname paper@SS24\endcsname{%
  J.~Sedlar and R.~\v{S}krekovski.
  \href{https://arxiv.org/abs/2402.06008}{%
    \emph{Proper $\mathbb{Z}_4 \times \mathbb{Z}_2$-colorings: structural characterization
    with application to some snarks}}.
  Preprint, arXiv:2402.06008 (2024).}

\title[Graph Puzzles V.3-preview: Proper \texorpdfstring{$\Z_3 \times \Z_3$}{Z3 x Z3}-colourings]{%
  Graph Puzzles V.3-preview: Proper \texorpdfstring{$\Z_3 \times \Z_3$}{Z3 x Z3}-colourings
  of bridgeless cubic graphs}
\author{Nikolay Ulyanov + AI-Slop}
\date{24 December 2026}
\hypersetup{
  pdftitle={Graph Puzzles V.3-preview: Proper Z3 x Z3-colourings of bridgeless cubic graphs},
  pdfsubject={GP V.3: Proper Z3 x Z3-colourings of bridgeless cubic graphs},
  pdfauthor={Nikolay Ulyanov + AI-Slop},
  colorlinks=true,
  linkcolor=blue!50!black,
  citecolor=blue!50!black,
  urlcolor=blue!50!black
}

\begin{document}
\selectlanguage{english}
\maketitle
Nikolay Ulyanov\textsuperscript{*} + AI-Slop%
\marginnote{\textsuperscript{*}{\scriptsize\href{mailto:ulyanick@gmail.com}{ulyanick@gmail.com}}}\par

\begin{abstract}
\noindent\newthought{Abstract. }
For an abelian group $A$, a proper $A$-colouring of a cubic graph is an
edge-colouring by non-zero elements of $A$ in which the three colours
at each vertex are pairwise distinct and sum to zero. We prove that
every bridgeless cubic graph has a proper $\Z_3 \times \Z_3$-colouring.
Equivalently, every bridgeless cubic graph can be coloured by the
points of the M\"obius--Kantor configuration, the affine plane
$\AG(2,3)$ with one point removed, so that the colours at each vertex
form a line. This settles the case $A = \Z_3 \times \Z_3$ of the
conjecture of M\'a\v{c}ajov\'a, Raspaud and \v{S}koviera that every
bridgeless cubic graph has a proper $A$-colouring for each of the
groups $\Z_4 \times \Z_2$, $\Z_3 \times \Z_3$, $\Z_{10}$ and $\Z_{11}$.
We start from the theorem of M\'a\v{c}ajov\'a and \v{S}koviera that
every bridgeless cubic graph has a colouring by the Fano plane using at
most six lines. The second coordinates of the colours are then chosen
along Euler tours: we contract the circuits of a $2$-factor, take an
even subgraph of the resulting graph, and follow an Euler tour of each
of its components. We also determine, for every non-empty set of lines of
the M\"obius--Kantor configuration, whether the configuration formed by
these lines admits a homomorphism to a single line, and whether it
admits homomorphisms to the configurations of proper colourings by
$\Z_4 \times \Z_2$, $\Z_{10}$ and $\Z_{11}$. As a
consequence, a proper $\Z_3 \times \Z_3$-colouring of a cubic graph
that is not $3$-edge-colourable can be turned into a proper colouring
by $\Z_4 \times \Z_2$, $\Z_{10}$ or $\Z_{11}$ by applying a fixed
mapping to its colours if and only if three of the lines of the
M\"obius--Kantor configuration that it leaves unused are pairwise
non-parallel and have no common point.
\end{abstract}
\noindent\rule{\linewidth}{0.4pt}

\Needspace{7\baselineskip}
\section{Introduction}

Let $A$ be a finite abelian group, written additively, and let $G$ be a
cubic graph. An \emph{$A$-colouring} of $G$ is a mapping
$c \colon E(G) \to A \setminus \{0\}$ such that, at every vertex of
$G$, the colours of the three incident edges sum to $0$. It is
\emph{proper} if the three colours at every vertex are pairwise
distinct. An edge has the same colour at both of its ends, so
$A$-colourings are an undirected analogue of nowhere-zero $A$-flows.
They also generalise $3$-edge-colourings, which are the
$\Z_2 \times \Z_2$-colourings. Archdeacon~\bothcite{Arc86} introduced
$A$-colourings and conjectured that every bridgeless cubic graph has an
$A$-colouring whenever $|A| \ge 5$. M\'a\v{c}ajov\'a, Raspaud and
\v{S}koviera~\bothcite{MRS05} proved this conjecture and began the study
of proper $A$-colourings. They proposed the following conjecture.

\begin{conjecturenn}[M\'a\v{c}ajov\'a, Raspaud and \v{S}koviera {\citep[Conjecture~3.2]{MRS05}}]
Every bridgeless cubic graph has a proper $A$-colouring for each of the
groups $\Z_4 \times \Z_2$, $\Z_3 \times \Z_3$, $\Z_{10}$ and $\Z_{11}$.
\end{conjecturenn}

For every other finite abelian group $A$
the results recalled below decide whether every bridgeless cubic graph
has a proper $A$-colouring. We prove the conjecture for
$A = \Z_3 \times \Z_3$: every bridgeless cubic graph has a proper
$\Z_3 \times \Z_3$-colouring (\cref{thm:main}). We also determine when
such a colouring can be turned into a proper colouring by one of the
other three groups by applying a fixed mapping to its colours
(\cref{thm:subconfigs} and \cref{cor:transfer}). All graphs in this
paper are finite and may have parallel edges and loops.

We follow the paper of Kr\'al', M\'a\v{c}ajov\'a, Pangr\'ac, Raspaud,
Sereni and \v{S}koviera~\bothcite{KMP+09} in treating proper
$A$-colourings as colourings by configurations. A \emph{configuration}, or partial
Steiner triple system, is a pair $(P, \mathcal{B})$ consisting of a set
$P$ of \emph{points} and a family $\mathcal{B}$ of three-element
subsets of $P$, called \emph{blocks}, such that every point lies in
some block and any two distinct points lie together in at most one
block. A \emph{subconfiguration} of a configuration $\mathcal{C}$
consists of some of the blocks of $\mathcal{C}$ and the points that
they cover. A \emph{$\mathcal{C}$-colouring} of a cubic graph $G$ is a
mapping from $E(G)$ to the set of points of $\mathcal{C}$ under which
the three edges at each vertex of $G$ receive the three points of a
block. For an abelian group $A$, finite or infinite, let $C(A)$ denote
the configuration whose blocks are the three-element subsets
$\{x, y, z\}$ of $A \setminus \{0\}$ with $x + y + z = 0$. The proper
$A$-colourings of a cubic graph are then exactly its
$C(A)$-colourings.

A \emph{Steiner triple system} is a configuration in which any two
distinct points lie together in exactly one block, and its
\emph{order} is the number of its points. Archdeacon also proposed the
study of colourings of cubic graphs by Steiner triple systems and
conjectured that every bridgeless cubic graph has an
$\mathcal{S}$-colouring for every Steiner triple system $\mathcal{S}$
of order greater than three \citep[Section~1]{KMP+09}. Holroyd and
\v{S}koviera~\bothcite{HS04} confirmed the conjecture; see
Theorem~1.2 there. The two smallest such systems are the Fano
plane $\PG(2,2)$, whose points are the non-zero elements of $\Z_2^3$,
and the affine plane $\AG(2,3)$, whose points are the elements of
$\Z_3^2$. In both planes the blocks, called \emph{lines}, are the
three-element sets of points with sum zero. A colouring by $\PG(2,2)$
is a \emph{Fano colouring}. Colourings by configurations of lines in
these two planes were studied by M\'a\v{c}ajov\'a and
\v{S}koviera~\bothcite{MS05} and in \citep{KMP+09}.

All but four of the finite abelian groups are settled as follows. By
\citep[Proposition~5.1]{KMP+09}, the configuration $C(A)$ has no blocks when $|A| \le 5$ and
$A \not\cong \Z_2 \times \Z_2$, and when $A$ is one of
$\Z_2 \times \Z_2$, $\Z_6$, $\Z_7$, $\Z_8$ and $\Z_9$, a cubic graph
has a proper $A$-colouring if and only if it is $3$-edge-colourable. If
$|A| \ge 12$ or $A \cong \Z_2 \times \Z_2 \times \Z_2$, then every
bridgeless cubic graph has a proper $A$-colouring
\citep[Theorem~5.2]{KMP+09}; for $|A| \ge 12$ this was announced, with
a sketch of the proof, as \citep[Theorem~2.1]{MRS05}. This leaves the
four groups $\Z_4 \times \Z_2$, $\Z_3 \times \Z_3$, $\Z_{10}$ and
$\Z_{11}$, which are called \emph{exceptional}. The conjecture of
M\'a\v{c}ajov\'a, Raspaud and \v{S}koviera concerns exactly the
exceptional groups; it is restated as
\citep[Conjecture~5.3]{KMP+09}.

This conjecture would follow from a conjecture on Fano colourings. For
$4 \le m \le 7$ let $F_m$ denote the configuration formed by $m$ lines
of the Fano plane that cover all seven points; it is unique up to
isomorphism \citep[Section~2]{KMP+09}. For each exceptional group $A$
the configuration $C(A)$ contains a copy of $F_4$, so the conjecture is
implied by the Four-Line Conjecture \citep[Conjecture~4.3]{MS05},
which asserts that every bridgeless cubic graph is $F_4$-colourable;
the implication is pointed out in \citep[Section~3]{MRS05}. By
\citep[Theorem~4.6]{MS05}, the Four-Line Conjecture is in turn
equivalent to Conjecture~4.2 of Fan and Raspaud~\bothcite{FR94} that
every bridgeless cubic graph has three perfect matchings with empty
intersection. These two conjectures are known to hold for bridgeless
cubic graphs of oddness at most two, that is, for those with a
$2$-factor that has at most two odd circuits: M\'a\v{c}ajov\'a and
\v{S}koviera~\bothcite{MS14} proved that every such graph has three
perfect matchings with empty intersection. Such a graph is therefore
$F_4$-colourable \citep[Theorem~3.1]{KMP+09} and has a proper
$A$-colouring for every exceptional group $A$. M\'a\v{c}ajov\'a and \v{S}koviera had
announced their theorem on perfect matchings in~\bothcite{MS09} as
Theorem~1.2, with a sketch of the proof.

The affine plane $\AG(2,3)$ also contains a copy of $F_4$, which covers
seven of its nine points. Adding a fifth line of $\AG(2,3)$ that lies
in these seven points gives the \emph{mitre} configuration, and adding
a fifth line that contains exactly one further point gives the
eight-point configuration denoted by $A_5$
\citep[Section~2]{KMP+09}; each is unique up to isomorphism. The
Five-Line Conjecture asserts that every bridgeless cubic graph is
$F_5$-colourable, and the Mitre Conjecture that every bridgeless cubic
graph has a colouring by the mitre
\citep[Conjectures~2.3 and~2.4]{KMP+09}; both were proposed in
\citep[Conjectures~5.1 and~5.2]{MS05}. A bridgeless cubic graph is
$F_5$-colourable if and only if it is $A_5$-colourable
\citep[Theorem~3.2]{KMP+09}. Since $C(\Z_4 \times \Z_2)$ is isomorphic
to $F_5$, and each of $C(\Z_3 \times \Z_3)$, $C(\Z_{10})$ and
$C(\Z_{11})$ contains a copy of $A_5$, a cubic graph with a proper
$\Z_4 \times \Z_2$-colouring has a proper $A$-colouring for each of the
other three exceptional groups \citep[Theorem~5.4]{KMP+09}. Sedlar and
\v{S}krekovski~\bothcite{SS24} characterised the cubic graphs with a
proper $\Z_4 \times \Z_2$-colouring in terms of a matching in a
$2$-factor; see Theorem~4 there.

Our main result settles the case $A = \Z_3 \times \Z_3$ of the
conjecture of M\'a\v{c}ajov\'a, Raspaud and \v{S}koviera. The blocks of $C(\Z_3 \times \Z_3)$ are the eight lines of
$\AG(2,3)$ that avoid the origin. This configuration, the affine plane with one point removed, is
the \emph{M\"obius--Kantor configuration}, the unique symmetric
$8_3$-configuration \citep[Section~7]{KMP+09}; its incidence graph is
the generalised Petersen graph $\GP(8,3)$.

\begin{theorem}\label{thm:main}
Every bridgeless cubic graph admits a proper
$\Z_3 \times \Z_3$-colouring.
\end{theorem}

Every bridgeless cubic graph has an $\AG(2,3)$-colouring
\citep[Theorem~1.2]{HS04}. Since the translations of $\Z_3^2$ are
automorphisms of $\AG(2,3)$, \cref{thm:main} is equivalent to the
statement that such a colouring can always be chosen so that one of the
nine points is unused. The configuration $C(\Z_3 \times \Z_3)$ contains
copies of $A_5$ and, by \cref{lem:mitre} below, of the mitre. Hence
\cref{thm:main} would follow from the Five-Line Conjecture as well as
from the Mitre Conjecture.

Our second result concerns the passage from $\Z_3 \times \Z_3$ to the
other exceptional groups. A \emph{homomorphism} from a configuration
$(P, \mathcal{B})$ to a configuration $(P', \mathcal{B}')$ is a mapping
$P \to P'$ that carries every block of $\mathcal{B}$ onto a block of
$\mathcal{B}'$; composing a colouring by the first configuration with
such a homomorphism gives a colouring by the second. Let $I$ be the
configuration with three points and one block, so that the
$I$-colourings are the $3$-edge-colourings. As in
\citep[Section~2]{KMP+09}, we say that a non-empty configuration is of
\emph{class~$1$} if it admits a homomorphism to $I$, and of
\emph{class~$2$} otherwise. Kr\'al' et al.\ observed that none of the
four configurations $C(A)$ with $A$ exceptional admits a homomorphism
to another \citep[Section~5]{KMP+09}. A given proper
$\Z_3 \times \Z_3$-colouring may use only some of the eight blocks,
however, and the subconfiguration formed by the blocks that it uses may
admit such a homomorphism. We determine when this happens.

Two blocks of $C(\Z_3 \times \Z_3)$ are \emph{parallel} if they are
disjoint, that is, if they are parallel lines of $\AG(2,3)$. The eight
blocks form four \emph{parallel pairs}, and every point lies in exactly
three blocks. Three blocks form a \emph{triangle} if they are pairwise
non-parallel and have no common point. For a point
$x \in \Z_3^2 \setminus \{0\}$, let $\Mconf_x$ denote the
subconfiguration formed by the five blocks that miss $x$; it is
isomorphic to the mitre configuration (\cref{lem:mitre}).

\begin{theorem}\label{thm:subconfigs}
Let $\mathcal{S}$ be a non-empty subconfiguration of
$C(\Z_3 \times \Z_3)$, and let $\mathcal{O}$ be the set of blocks of
$C(\Z_3 \times \Z_3)$ omitted from $\mathcal{S}$.
\begin{enumerate}
  \item The configuration $\mathcal{S}$ is of class~$1$ if and only if
    $\mathcal{O}$ contains a parallel pair.
  \item If $\mathcal{S}$ is of class~$2$, then exactly one of the
    following holds: all blocks of $\mathcal{O}$ pass through a common
    point of $\Z_3^2 \setminus \{0\}$, or $\mathcal{O}$ contains a
    triangle.
  \item If all blocks of $\mathcal{O}$ pass through a point
    $x \in \Z_3^2 \setminus \{0\}$, then
    $\Mconf_x \subseteq \mathcal{S}$, and $\mathcal{S}$ admits no
    homomorphism to $C(A)$ whenever the abelian group $A$ has no
    element of order $3$; in particular, it admits none for
    $A \in \{\Z_4 \times \Z_2, \Z_{10}, \Z_{11}\}$.
  \item If $\mathcal{S}$ is of class~$2$ and $\mathcal{O}$ contains a
    triangle, then $\mathcal{S}$ is isomorphic to $A_5$ or to $F_4$,
    according as it has five or four blocks, and it admits
    homomorphisms to each of $C(\Z_4 \times \Z_2)$, $C(\Z_{10})$ and
    $C(\Z_{11})$.
\end{enumerate}
Of the $255$ possible sets $\mathcal{O}$, exactly $174$ contain a
parallel pair. In $41$ of the other $81$ sets all blocks pass through a
common point: these are the empty set, the $8$ single blocks,
$24$ pairs and $8$ triples of blocks. The remaining $40$ are the $24$
triangles and $16$ sets of four blocks, each of which contains a
triangle.
\end{theorem}

For $\mathcal{O} = \emptyset$ the first alternative of \textup{(ii)}
holds vacuously, and so does the hypothesis of \textup{(iii)} for every
point $x$. A configuration of class~$1$ admits a homomorphism to every
non-empty configuration, because $I$ does. Together with parts
\textup{(ii)}--\textup{(iv)}, this decides for every $\mathcal{S}$
whether $\mathcal{S}$ admits a homomorphism to $C(A)$ for
$A \in \{\Z_4 \times \Z_2, \Z_{10}, \Z_{11}\}$. A cubic graph that is
not $3$-edge-colourable can be coloured only by configurations of
class~$2$. \Cref{thm:subconfigs} therefore shows that a proper
$\Z_3 \times \Z_3$-colouring of such a graph can be turned into a
proper colouring by another exceptional group by applying a fixed
mapping to its colours if and only if the blocks that it leaves unused
contain a triangle (\cref{cor:transfer}).

The proof of \cref{thm:main} starts from the theorem of M\'a\v{c}ajov\'a
and \v{S}koviera that every bridgeless cubic graph $G$ has a Fano
colouring using at most six lines \citep[Theorem~1.1]{MS05}. Such a
colouring provides a $1$-factor $M$ of $G$ and two edge-disjoint parity
subgraphs of the graph $Q$ obtained from $G$ by contracting each circuit
of the $2$-factor $F = G - E(M)$; a parity subgraph of $Q$ is a spanning
subgraph in which the degree of every vertex has the same parity as in
$Q$. From these data Kr\'al' et al.\ construct, in the
proof of \citep[Theorem~3.2]{KMP+09}, a colouring of $G$ by six lines
of $\AG(2,3)$, two of which pass through the origin. We use the same
data in a different way. The first parity subgraph is thinned to an
acyclic spanning subgraph $U$ of $Q$ that still has the prescribed degree parities, and the
first coordinate of our colouring vanishes exactly on the edges of $M$
outside $U$. These edges form an even subgraph $R$ of $Q$, and on
them the second coordinate has to be $1$ or $-1$. The second parity
subgraph lies in $R$ and gives a parity condition in each component of
$R$. This condition allows us to choose the signs along an Euler tour
of each component in such a way that the second coordinate extends to
every circuit of $F$. We fix such an extension. On each circuit we may
still add a constant multiple of the first coordinate to the second,
and since $U$ is a forest, these constants can be chosen so that every
edge of $U$ receives the same colour from both of its ends.

\Cref{sec:prelim} collects the preliminaries, \cref{sec:proof} proves
\cref{thm:main}, and \cref{sec:homomorphisms} proves
\cref{thm:subconfigs} and \cref{cor:transfer}.

\section{Preliminaries}\label{sec:prelim}

A loop contributes $2$ to the degree of its vertex. In a cubic graph the
third edge at a vertex with a loop is a bridge, so bridgeless cubic
graphs have no loops. Their $2$-factors may contain circuits of
length~$2$, and the quotient graphs defined below may have parallel
edges and loops. A \emph{circuit} is a connected $2$-regular graph; a
loop is a circuit of length~$1$, and two parallel edges form a circuit
of length~$2$.

We write the elements of $\Z_3$ as $0$, $1$ and $-1$ and use the
multiplication of the field $\Z_3$, in which $1$ and $-1$ have square
$1$. As in the proof of \citep[Theorem~3.2]{KMP+09}, we call a mapping
$f \colon E(G) \to \Z_3$ a \emph{weak $3$-edge-colouring} of a cubic
graph $G$ if, at every vertex of $G$, the three incident values are
either all distinct or all equal; equivalently, their sum is $0$. The
vertices at which the three values are equal form the \emph{weakness
set} of $f$.

A \emph{parity subgraph} of a graph $H$ is a spanning subgraph $W$ of
$H$ such that $\deg_W(v) \equiv \deg_H(v) \pmod 2$ for every
$v \in V(H)$. Equivalently, $H - E(W)$ is an \emph{even subgraph} of
$H$, that is, a spanning subgraph in which every vertex has even
degree. Let $M$ be a $1$-factor of a cubic graph $G$, and let
$F = G - E(M)$ be the complementary $2$-factor. The \emph{quotient
graph} $Q = G/F$ is obtained from $G$ by contracting each circuit $C$ of
$F$ to a single vertex, again denoted by $C$. Its edges are the edges
of $M$, and a chord of a circuit $C$ of $F$ becomes a loop at $C$. Thus
$E(Q) = E(M)$ and $\deg_Q(C) = |V(C)|$ for every circuit $C$ of $F$.

The six-line theorem enters the proof of \cref{thm:main} through the
following lemma.

\begin{lemma}\label{lem:starting-data}
Every bridgeless cubic graph $G$ has a $1$-factor $M$ such that, for
$F = G - E(M)$ and $Q = G/F$, the graph $Q$ has an acyclic spanning
subgraph $U$ with the following properties.
\begin{enumerate}
  \item $U$ is a parity subgraph of $Q$, so $R = Q - E(U)$ is an even
    subgraph of $Q$.
  \item Every component of $R$ contains an even number of vertices $C$
    for which $\deg_U(C)$ is odd.
\end{enumerate}
\end{lemma}

\begin{proof}
By \citep[Theorem~1.1]{MS05}, the graph $G$ has a Fano colouring that
uses at most six lines. Applying a linear automorphism of $\Z_2^3$, we
may assume that the line formed by the three points with first
coordinate $0$ is unused. For $j = 1, 2, 3$ let $G_j$ be the spanning
subgraph of $G$ formed by the edges whose colour has $j$th coordinate
$0$, as in the proof of \citep[Theorem~3.1]{KMP+09}. The three colours
at a vertex sum to zero, so one or three of them have $j$th coordinate
$0$, and $G_j$ is a parity subgraph of $G$. Three colours with first
coordinate $0$ would form the unused line, so $M = G_1$ is a
$1$-factor. No edge lies in all of $G_1$, $G_2$ and $G_3$, because its
colour is non-zero.

Let $F = G - E(M)$ and $Q = G/F$. For $j = 2, 3$ let $W_j$ be the
spanning subgraph of $Q$ with edge set $E(G_j) \cap E(M)$; in the
notation of \citep[Section~3]{KMP+09} it is the quotient $G_j/F$. The
graphs $W_2$ and $W_3$ are edge-disjoint, since a common edge would lie
in $G_1$, $G_2$ and $G_3$. They are parity subgraphs of $Q$: this is
the property of quotient graphs stated, without proof, before
Theorem~3.2 there. To verify it, let $C$ be a circuit of $F$. The sum
of $\deg_{G_j}(v)$ over $v \in V(C)$ is congruent to $|V(C)|$ modulo
$2$,
and it exceeds $\deg_{W_j}(C)$ by twice the number of edges of $G_j$ on
$C$; hence
\[
  \deg_{W_j}(C) \equiv |V(C)| = \deg_Q(C) \pmod 2.
\]

Deleting the edges of a circuit of $W_2$ lowers every degree by $0$ or
$2$ and so leaves a parity subgraph of $Q$. We delete circuits until
none remains and obtain an acyclic parity subgraph $U \subseteq W_2$ of
$Q$. Put $R = Q - E(U)$. Then
$\deg_R(C) = \deg_Q(C) - \deg_U(C) \equiv 0 \pmod 2$ for every
$C \in V(Q)$, which proves~\textup{(i)}.

Since $U \subseteq W_2$, the graph $W_3$ is a subgraph of $R$. Both $U$
and $W_3$ are parity subgraphs of $Q$, so
\[
  \deg_{W_3}(C) \equiv \deg_Q(C) \equiv \deg_U(C) \pmod 2
\]
for every $C \in V(Q)$. Let $K$ be a component of $R$. The edges of
$W_3$ with an end in $K$ lie in $K$, and they form a graph on $V(K)$
whose vertices of odd degree are the vertices $C$ with $\deg_U(C)$ odd.
Their number is even, as in every graph, which
proves~\textup{(ii)}.
\end{proof}

The second parity subgraph $W_3$ is used only in the proof of
property~\textup{(ii)}, which does not follow from~\textup{(i)}. For example,
let $G$ be obtained from $K_4$ by replacing each vertex with a circuit
of length~$3$, and let $M$ consist of the six edges outside these
circuits. Then $Q$ is isomorphic to $K_4$, and a spanning star $U$ of
$Q$ satisfies~\textup{(i)}, while $R = Q - E(U)$ has two components,
which contain one and three vertices of odd degree in $U$.

\section{Proof of Theorem~\ref{thm:main}}\label{sec:proof}

Throughout this section $G$ is a bridgeless cubic graph, and $M$, $F$,
$Q = G/F$, $U$ and $R = Q - E(U)$ are as in \cref{lem:starting-data}.
The vertices of $Q$ are the circuits of $F$, and
$E(Q) = E(M) = E(U) \cup E(R)$. For a circuit $C$ of $F$ we write
$d_C = \deg_U(C)$. The colour of an edge $e$ of $G$ will be a pair
$(f(e), g(e)) \in \Z_3 \times \Z_3$. The first coordinate $f$ is
constructed in \cref{subsec:first-coord}, where we also derive the
conditions that the second coordinate $g$ must satisfy.
\Cref{subsec:euler-tour} supplies the values of $g$ on $E(R)$, and
\cref{subsec:completion} completes the construction.

For a vertex $v$ of $G$ let $e_v$ denote the edge of $M$ incident with
$v$. We call $v$ \emph{special} if $e_v \in E(U)$ and \emph{ordinary}
if $e_v \in E(R)$. For a circuit $C$ of $F$ let $\Vspec(C)$ and
$\Vord(C)$ be the sets of special and of ordinary vertices of $C$; thus
$|\Vspec(C)| = d_C$ and $|\Vord(C)| = \deg_R(C) = |V(C)| - d_C$. We fix
a cyclic orientation of every circuit $C$ of $F$ and, for $v \in V(C)$,
denote by $e^-(v)$ and $e^+(v)$ the edges of $C$ that enter and leave
$v$. If $|V(C)| = 2$, these are the two parallel edges of $C$.

\subsection{The first coordinate and the conditions on the second}\label{subsec:first-coord}

We construct a weak $3$-edge-colouring $f \colon E(G) \to \Z_3$ that
vanishes exactly on $E(R)$ and whose weakness set is the set of special
vertices.

Put $f(e) = 0$ for $e \in E(R)$. Let $C$ be a circuit of $F$. The
number $|\Vord(C)| = \deg_R(C)$ is even by
\cref{lem:starting-data}\textup{(i)}, so we can assign values
$f(e) \in \{1, -1\}$ to the edges of $C$ in such a way that, for every
$v \in V(C)$,
\begin{equation}\label{eq:f-rule}
  f(e^+(v)) =
  \begin{cases}
    -f(e^-(v)) & \text{if } v \in \Vord(C), \\
    \phantom{-}f(e^-(v)) & \text{if } v \in \Vspec(C).
  \end{cases}
\end{equation}
Thus $f$ changes sign along $C$ exactly at the ordinary vertices.
Multiplying $f$ by $-1$ on all edges of $C$ preserves \eqref{eq:f-rule}.
Now let $e = u_1 u_2$ be an edge of $U$, with $u_1$ on the circuit $C_1$
and $u_2$ on the circuit $C_2$. By \eqref{eq:f-rule}, $f$ has the same
value on $e^-(u_i)$ and $e^+(u_i)$, and we want this value to be the
same for $i = 1$ and $i = 2$. Since $U$ is a forest, this can be
achieved for all edges of $U$ at once. We choose a root in each
component of $U$ and go through the circuits in order of increasing
distance from the root in $U$, multiplying $f$ by $-1$ on a circuit
whenever this is needed for agreement along the edge of $U$ that leads
to it from the root. For $e \in E(U)$ we then let $f(e)$ be the common
value of $f$ on the four edges of $F$ at the two ends of $e$.

By construction, $f(e) \in \{1, -1\}$ for all $e \in E(F) \cup E(U)$
and $f(e) = 0$ for all $e \in E(R)$. At an ordinary vertex $v$ the three values of $f$
are $f(e^-(v))$, $-f(e^-(v))$ and $0$, which are pairwise distinct and
sum to $0$. At a special vertex $v$ the three values are equal to
$f(e_v) \in \{1, -1\}$, and their sum is again $0$.

We look for the second coordinate $g \colon E(G) \to \Z_3$ in the form
\begin{equation}\label{eq:g-ansatz}
  g(e) =
  \begin{cases}
    f(e)\,h(e) & \text{if } e \in E(F) \cup E(U), \\
    q(e)       & \text{if } e \in E(R),
  \end{cases}
\end{equation}
where the mappings $q \colon E(R) \to \{1, -1\}$ and
$h \colon E(F) \cup E(U) \to \Z_3$ remain to be chosen. Whatever the
choice, $(f(e), g(e)) \ne (0, 0)$ for every edge $e$, because
$f(e) \ne 0$ on $E(F) \cup E(U)$ and $g(e) = q(e) \ne 0$ on $E(R)$. The
mapping $(f, g)$ is therefore a proper $\Z_3 \times \Z_3$-colouring of
$G$ if and only if, at every vertex, the three colours are pairwise
distinct and their second coordinates sum to $0$. We now express these
requirements in terms of $q$ and $h$. See Figure~\hyperlink{gp:fig:local-rules}{1}.

\begin{figure}[tb]
\hypertarget{gp:fig:local-rules}{}%
\centering
\begin{tikzpicture}[scale=1.0]
  \begin{scope}[xshift=0cm]
    \node[vtx] (v) at (0,0) {};
    \draw[dirarc] (-2.1,0) -- (v)
      node[midway,above=2pt,elbl] {$(f_-,\, f_- h_-)$}
      node[midway,below=2pt,elbl] {$e^-(v)$};
    \draw[dirarc] (v) -- (2.1,0)
      node[midway,above=2pt,elbl] {$(-f_-,\, -f_- h_+)$}
      node[midway,below=2pt,elbl] {$e^+(v)$};
    \draw[gedge,dashed] (v) -- (0,-1.48)
      node[midway,right=3pt,elbl] {$(0,\, q(e_v))$}
      node[below=1pt,elbl] {$e_v \in E(R)$};
    \node[above=5pt,plbl] at (0,0.62) {\textbf{(a)} Ordinary vertex $v \in \Vord(C)$};
    \node[plbl] at (0,-2.18) {$h_+ - h_- = f_-\,q(e_v)$};
  \end{scope}

  \begin{scope}[xshift=6.3cm]
    \node[svtx] (w) at (0,0) {};
    \draw[dirarc] (-2.1,0) -- (w)
      node[midway,above=2pt,elbl] {$(f_-,\, f_- h_-)$}
      node[midway,below=2pt,elbl] {$e^-(v)$};
    \draw[dirarc] (w) -- (2.1,0)
      node[midway,above=2pt,elbl] {$(f_-,\, f_- h_+)$}
      node[midway,below=2pt,elbl] {$e^+(v)$};
    \draw[gedge] (w) -- (0,-1.48)
      node[midway,right=3pt,elbl] {$(f_-,\, f_- h(e_v))$}
      node[below=1pt,elbl] {$e_v \in E(U)$};
    \node[above=5pt,plbl] at (0,0.62) {\textbf{(b)} Special vertex $v \in \Vspec(C)$};
    \node[plbl] at (0,-2.18) {$h_+ - h_- \ne 0,\quad h(e_v) = -h_- - h_+$};
  \end{scope}
\end{tikzpicture}
\caption{The colours $(f, g)$ at an ordinary vertex and at a special
  vertex $v$ on a circuit $C$ of $F$, with the conditions that they
  impose on $h$. We write $f_-$ for $f(e^-(v))$, $h_-$ for $h(e^-(v))$
  and $h_+$ for $h(e^+(v))$.}
\end{figure}
\ifnum\value{figure}=1\relax\else
  \PackageError{graph-puzzles}{Check references to fig:local-rules}{}\fi

Let $v$ be an ordinary vertex of a circuit $C$ of $F$. The three values
of $f$ at $v$ are pairwise distinct, and hence so are the three
colours. Since $f(e^+(v)) = -f(e^-(v))$, the second coordinates sum to
$0$ if and only if
\[
  f(e^-(v))\,h(e^-(v)) - f(e^-(v))\,h(e^+(v)) + q(e_v) = 0.
\]
As $f(e^-(v))^2 = 1$, this is equivalent to
\begin{equation}\label{eq:ord-inc}
  h(e^+(v)) - h(e^-(v)) = f(e^-(v))\,q(e_v).
\end{equation}

Let $v$ be a special vertex of $C$. The three edges at $v$ have the
same first coordinate $f(e_v) \in \{1, -1\}$, and their second
coordinates are the products of $f(e_v)$ with $h(e^-(v))$, $h(e^+(v))$
and $h(e_v)$. Three elements of $\Z_3$ that are pairwise distinct have
sum $0$. The three colours at $v$ are therefore pairwise distinct with
sum $(0, 0)$ if and only if $h(e^-(v))$, $h(e^+(v))$ and $h(e_v)$ are
pairwise distinct, that is, if and only if
\begin{equation}\label{eq:spec-inc}
  h(e^+(v)) - h(e^-(v)) \ne 0
  \quad\text{and}\quad
  h(e_v) = -h(e^-(v)) - h(e^+(v)).
\end{equation}
To summarise, $(f, g)$ is a proper $\Z_3 \times \Z_3$-colouring of $G$
if and only if $h$ satisfies \eqref{eq:ord-inc} at every ordinary
vertex and \eqref{eq:spec-inc} at every special vertex.

For an ordinary vertex $v$ put
$\varepsilon(v) = f(e^-(v)) \in \{1, -1\}$, and for a mapping
$q \colon E(R) \to \{1, -1\}$ and a circuit $C$ of $F$ let
\begin{equation}\label{eq:bC-def}
  b_C(q) = \sum_{v \in \Vord(C)} \varepsilon(v)\,q(e_v) \in \Z_3.
\end{equation}
If an edge $e$ of $R$ is a chord of $C$, and thus a loop at $C$ in $Q$,
then its two ends $v$ and $w$ both lie in $\Vord(C)$, and $q(e)$ enters
\eqref{eq:bC-def} twice, with the coefficients $\varepsilon(v)$ and
$\varepsilon(w)$.

Fix $q$ and a circuit $C$ of $F$. For a mapping
$h \colon E(C) \to \Z_3$, the increments
$\Delta_v = h(e^+(v)) - h(e^-(v))$, $v \in V(C)$, sum to $0$, because
every edge of $C$ is $e^+(v)$ for one vertex $v$ and $e^-(v)$ for one
vertex $v$. Conversely, let $(\Delta_v)_{v \in V(C)}$ be a family of
elements of $\Z_3$ with sum $0$. Choosing the value of $h$ on one edge
of $C$ and adding the increments $\Delta_v$ one after another around
$C$, we obtain a mapping $h \colon E(C) \to \Z_3$ with these
increments; the values agree on return to the first edge because the
sum is $0$. The mapping $h$ is determined by its increments up to an
additive constant. Now condition \eqref{eq:ord-inc} prescribes
$\Delta_v = \varepsilon(v)\,q(e_v)$ at the ordinary vertices of $C$,
and the first part of \eqref{eq:spec-inc} requires
$\Delta_v \in \{1, -1\}$ at the special ones. The prescribed increments
sum to $b_C(q)$. Hence a mapping $h$ on $E(C)$ meeting these conditions
exists if and only if we can choose $\Delta_v \in \{1, -1\}$ for
$v \in \Vspec(C)$ so that
\[
  \sum_{v \in \Vspec(C)} \Delta_v = -b_C(q).
\]
When $d_C \ge 2$, this is possible for every value of $b_C(q)$: we
choose $d_C - 2$ of the increments arbitrarily and the last two so as to
reach the required sum, using $\{1, -1\} + \{1, -1\} = \Z_3$. When
$d_C \le 1$, it is possible if and only if
\begin{equation}\label{eq:target}
  b_C(q) = 0 \ \text{ if } d_C = 0,
  \qquad\text{and}\qquad
  b_C(q) \ne 0 \ \text{ if } d_C = 1.
\end{equation}

\subsection{Euler tours with alternating signs}\label{subsec:euler-tour}

The mapping $q$ is supplied by the following lemma.

\begin{lemma}\label{lem:q-exists}
There exists a mapping $q \colon E(R) \to \{1, -1\}$ satisfying
\eqref{eq:target} for every circuit $C$ of $F$.
\end{lemma}

\begin{proof}
Let $C$ be a circuit of $F$ with $\deg_R(C) = 0$. Then
$d_C = |V(C)| \ge 2$, because a bridgeless cubic graph has no loops,
and \eqref{eq:target} imposes no condition at $C$. Every other circuit of $F$ is a vertex of
a component of $R$ that has an edge. In such a component every vertex
has positive degree in $R$, and this degree is even by
\cref{lem:starting-data}\textup{(i)}. We shall find an Euler tour of
the component along which the signs $\varepsilon$ alternate, and
define $q$ along the tour.

We regard a trail of $R$ as a sequence of edges of $M$ in $G$. Every
edge of $R$ joins two distinct ordinary vertices, and every ordinary
vertex $v$ is an end of exactly one edge of $R$, namely $e_v$. Each
time a closed trail of $R$ passes through a vertex $C$ of $R$, it
enters the circuit $C$ along $e_v$ at some $v \in \Vord(C)$ and leaves
it along $e_w$ at some other $w \in \Vord(C)$; we call the pair
$\{v, w\}$ a \emph{transition} of the trail at $C$. A closed trail is
\emph{alternating} if $\varepsilon(w) = -\varepsilon(v)$ for each of
its transitions $\{v, w\}$.

We first show that, on every circuit $C$ of $F$, the two signs occur
equally often among the ordinary vertices. There is nothing to show if
$\deg_R(C) = 0$. Otherwise let $\deg_R(C) = 2k$, and let
$v_1, v_2, \dots, v_{2k}$ be the ordinary vertices of $C$ in the order
given by the orientation of $C$, with indices modulo $2k$. The vertices of $C$ strictly
between $v_i$ and $v_{i+1}$ are special, so by \eqref{eq:f-rule} the
mapping $f$ is constant on the path of $C$ from $v_i$ to $v_{i+1}$.
Consequently
\[
  \varepsilon(v_{i+1}) = f(e^-(v_{i+1})) = f(e^+(v_i)) = -f(e^-(v_i))
  = -\varepsilon(v_i)
\]
for every $i$, and $\varepsilon$ takes each of the values $1$ and $-1$
at exactly $k$ ordinary vertices of $C$.

We can therefore partition $\Vord(C)$, for every circuit $C$ of $F$,
into pairs $\{v, w\}$ with $\varepsilon(w) = -\varepsilon(v)$, and we
fix such a partition for each $C$. Consider the graph on the set of all
ordinary vertices of $G$ whose edges are the edges of $R$ and the
chosen pairs. Each ordinary vertex lies in one edge of $R$ and in one
pair, so this graph is $2$-regular, and on its circuits the edges of
$R$ alternate with the pairs. Following such a circuit, we
obtain a closed trail of $R$ whose transitions are the pairs on the
circuit. Thus the chosen pairs decompose $E(R)$ into alternating closed
trails, and each pair is a transition of exactly one trail.

Let $K$ be a component of $R$ with at least one edge, and suppose that
more than one of these trails is needed to cover $E(K)$. Let $T_1$ be
one of them. Since $K$ is connected, some edge of $K$ outside $T_1$ is
incident with a vertex $C$ through which $T_1$ passes; let $T_2$ be the
trail that contains this edge. Both trails pass through $C$. Let
$\{a, b\}$ be a transition of $T_1$ at $C$ and $\{a', b'\}$ a
transition of $T_2$ at $C$, where
$\varepsilon(a) = \varepsilon(a') = 1$ and
$\varepsilon(b) = \varepsilon(b') = -1$. Without the transition
$\{a, b\}$, the trail $T_1$ becomes a trail that begins with $e_a$ and
ends with $e_b$, and likewise $T_2$ without $\{a', b'\}$ begins with
$e_{a'}$ and ends with $e_{b'}$. If we replace the pairs $\{a, b\}$ and
$\{a', b'\}$ by $\{b, a'\}$ and $\{b', a\}$, these two trails are
joined into a single closed trail, which is again alternating. Repeating this step, we
arrive at a single alternating closed trail that covers $E(K)$, that
is, at an alternating Euler tour $T$ of $K$.

The tour $T$ has a transition at every vertex of $K$, since every
vertex of $K$ has positive degree in $R$. We mark some of these
transitions: one transition at each vertex $C$ of $K$ with $d_C = 1$
and, if the number of such vertices is odd, one further transition at a
vertex $C'$ of $K$ for which $d_{C'}$ is odd and at least $3$. A vertex
$C'$ of this kind exists in that case, because the number of vertices
$C$ of $K$ with $d_C$ odd is even by
\cref{lem:starting-data}\textup{(ii)}. The number of marked transitions
is then even. Exactly one transition is marked at each vertex of $K$
with $d_C = 1$, and none at the vertices with $d_C = 0$.

We give the value $1$ to one edge of $K$ and then go once around $T$
from this edge, defining $q$ on the edges of $K$ in the order of $T$:
the sign changes at each marked transition and is kept at each unmarked
one. Because the number of marked transitions is even, the last
transition of $T$, which leads back to the first edge, obeys the same
rule. Hence, for every transition $\{v, w\}$ of $T$, we have
$q(e_w) = -q(e_v)$ if the transition is marked and $q(e_w) = q(e_v)$
if it is unmarked.

It remains to verify \eqref{eq:target} at each vertex $C$ of $K$. The
transitions of $T$ at $C$ partition $\Vord(C)$ into pairs. Hence
$b_C(q)$ is the sum, over the transitions $\{v, w\}$ of $T$ at $C$,
labelled so that $\varepsilon(v) = 1$ and $\varepsilon(w) = -1$, of the
contributions
\[
  \varepsilon(v)\,q(e_v) + \varepsilon(w)\,q(e_w) = q(e_v) - q(e_w).
\]
An unmarked transition contributes $0$, and a marked transition
contributes $2q(e_v) = -q(e_v) \in \{1, -1\}$. When $d_C = 0$, no
transition at $C$ is marked, so $b_C(q) = 0$. When $d_C = 1$, exactly
one transition at $C$ is marked, so $b_C(q) \ne 0$. Thus $q$ satisfies
\eqref{eq:target} at every vertex of $K$, and hence for every circuit
of $F$.
\end{proof}

\subsection{Completion of the proof}\label{subsec:completion}

\begin{proof}[Proof of \cref{thm:main}]
Let $f$ be the weak $3$-edge-colouring of $G$ constructed in
\cref{subsec:first-coord}, and let $q \colon E(R) \to \{1, -1\}$ be a
mapping given by \cref{lem:q-exists}.

Let $C$ be a circuit of $F$. For $v \in \Vord(C)$ put
$\Delta_v = \varepsilon(v)\,q(e_v)$. Since $q$ satisfies
\eqref{eq:target}, we can choose $\Delta_v \in \{1, -1\}$ for
$v \in \Vspec(C)$ so that
$\sum_{v \in \Vspec(C)} \Delta_v = -b_C(q)$, as explained before
\eqref{eq:target}. Then $\sum_{v \in V(C)} \Delta_v = 0$ in $\Z_3$, and
so there is a mapping $h_0 \colon E(C) \to \Z_3$ with
\[
  h_0(e^+(v)) - h_0(e^-(v)) = \Delta_v
  \qquad\text{for every } v \in V(C).
\]
For $v \in \Vspec(C)$ let
$t_0(v) = -h_0(e^-(v)) - h_0(e^+(v)) \in \Z_3$. Since
$\Delta_v \in \{1, -1\}$, the elements $h_0(e^-(v))$, $h_0(e^+(v))$ and
$t_0(v)$ are the three distinct elements of $\Z_3$.

We may still add a constant $\gamma_C \in \Z_3$ to $h_0$ on each
circuit $C$. This leaves all increments unchanged, and since $-2 = 1$
in $\Z_3$, it replaces $t_0(v)$ for $v \in \Vspec(C)$ by
\[
  -(h_0(e^-(v)) + \gamma_C) - (h_0(e^+(v)) + \gamma_C)
  = t_0(v) - 2\gamma_C = t_0(v) + \gamma_C.
\]
By \eqref{eq:spec-inc}, the value of $h$ on an edge $e = u_1 u_2$ of
$U$, with $u_1 \in \Vspec(C_1)$ and $u_2 \in \Vspec(C_2)$, has to be
$t_0(u_1) + \gamma_{C_1}$ on account of $u_1$ and
$t_0(u_2) + \gamma_{C_2}$ on account of $u_2$. The two requirements
agree if and only if
\[
  \gamma_{C_2} - \gamma_{C_1} = t_0(u_1) - t_0(u_2).
\]
Since $U$ is a forest, these equations, one for each edge of $U$, have
a common solution $(\gamma_C)_{C \in V(Q)}$: we put $\gamma_C = 0$ at
one root in each component of $U$ and determine the other constants one
after another along the edges of $U$, moving away from the root.

Define $h(e) = h_0(e) + \gamma_C$ for $e \in E(C)$ and
$h(e) = t_0(u_1) + \gamma_{C_1} = t_0(u_2) + \gamma_{C_2}$ for
$e = u_1 u_2 \in E(U)$, and let $g \colon E(G) \to \Z_3$ be given by
\eqref{eq:g-ansatz}. Then $h$ satisfies \eqref{eq:ord-inc} at every
ordinary vertex and \eqref{eq:spec-inc} at every special vertex. By
\cref{subsec:first-coord}, the mapping $(f, g)$ is therefore a proper
$\Z_3 \times \Z_3$-colouring of $G$.
\end{proof}

\section{Homomorphisms from subconfigurations}\label{sec:homomorphisms}

In this section we prove \cref{thm:subconfigs} and derive
\cref{cor:transfer}. We use the following facts about $\AG(2,3)$. Its
twelve lines are the cosets of the four subgroups of order $3$ of
$\Z_3^2$. They form four parallel classes of three lines each, and two
lines from different classes meet in exactly one point. In each class
one line passes through the origin, and the other two form a parallel
pair of blocks of $C(\Z_3 \times \Z_3)$. A point
$x \in \Z_3^2 \setminus \{0\}$ lies on one line of each class, and the
line through $x$ and the origin is $\{0, x, -x\}$. Hence $x$ lies in
exactly three blocks, one from each parallel pair other than the pair
parallel to $\{0, x, -x\}$.

\begin{lemma}\label{lem:mitre}
For every $x \in \Z_3^2 \setminus \{0\}$, the subconfiguration
$\Mconf_x$ is isomorphic to the mitre configuration. If $A$ is an
abelian group and $\phi \colon \Mconf_x \to C(A)$ is a homomorphism,
then $3\,\phi(-x) = 0$ in $A$; in particular, $A$ contains an element
of order $3$.
\end{lemma}

\begin{proof}
The line of $\AG(2,3)$ through $x$ and $-x$ is $\{0, x, -x\}$, which is
not a block. Hence none of the three blocks through $x$ contains $-x$,
and the three blocks $L_1, L_2, L_3$ through $-x$ belong to $\Mconf_x$.
Any two of them meet only in $-x$, so they cover the six points of
$Y = \Z_3^2 \setminus \{0, x, -x\}$ in three disjoint pairs. The other
two blocks $L_4, L_5$ of $\Mconf_x$ contain neither $x$ nor $-x$, so
they are the two blocks parallel to $\{0, x, -x\}$. They partition $Y$
into two triples, and each of them meets each of $L_1$, $L_2$ and $L_3$
in a single point. Thus $\Mconf_x$ consists of three blocks through a
common point and two disjoint blocks that meet each of the three. This
is the mitre configuration as described in \citep[Section~5]{MS05}.

Now let $\phi \colon \Mconf_x \to C(A)$ be a homomorphism. It maps the
three points of each block of $\Mconf_x$ to the three points of a block
of $C(A)$, so the values of $\phi$ on each block of $\Mconf_x$ sum to
$0$ in $A$. We add these identities for the blocks $L_1, L_2, L_3$ and
subtract those for $L_4$ and $L_5$. Every point of $Y$ lies in one of
the first three blocks and in one of the last two and cancels, which
leaves
\[
  3\,\phi(-x) = \sum_{i=1}^3 \sum_{y \in L_i} \phi(y)
  - \sum_{i=4}^5 \sum_{y \in L_i} \phi(y) = 0.
\]
Since $\phi(-x) \in A \setminus \{0\}$, the element $\phi(-x)$ has order
$3$ in $A$.
\end{proof}

\begin{remark}
The group $\Z$ is torsion-free, so by \cref{lem:mitre} no configuration
$\Mconf_x$ admits a homomorphism to a subconfiguration of $C(\Z)$, and
in particular none to the configurations of integer colourings defined
in \citep[Section~6]{KMP+09}.
\end{remark}

\begin{proof}[Proof of \cref{thm:subconfigs}]
Let $\mathcal{S}$ and $\mathcal{O}$ be as in the statement.

Suppose first that $\mathcal{O}$ contains a parallel pair, and let
$L = \{0, x, -x\}$ be the line through the origin parallel to this
pair. The cosets of $L$ in $\Z_3^2$ are $L$ and the two blocks of the
pair, so they partition $\Z_3^2 \setminus \{0\}$ into three sets:
$\{x, -x\}$ and the two blocks. Every block of $\mathcal{S}$ is a line
of $\AG(2,3)$ that is not parallel to $L$, so it meets each coset of
$L$ in exactly one point. Mapping the three sets of the partition to
the three points of $I$ therefore gives a homomorphism
$\mathcal{S} \to I$, and $\mathcal{S}$ is of class~$1$.

Suppose next that all blocks of $\mathcal{O}$ pass through a point
$x \in \Z_3^2 \setminus \{0\}$. Then the five blocks that miss $x$
belong to $\mathcal{S}$, that is, $\Mconf_x \subseteq \mathcal{S}$. A
homomorphism $\mathcal{S} \to C(A)$ restricts to a homomorphism
$\Mconf_x \to C(A)$, so by \cref{lem:mitre} it can exist only if $A$
has an element of order $3$. The orders of $\Z_4 \times \Z_2$,
$\Z_{10}$ and $\Z_{11}$ are not divisible by $3$, which proves
\textup{(iii)}. Nor is the order of $\Z_2 \times \Z_2$, and
$C(\Z_2 \times \Z_2)$ is isomorphic to $I$; hence $\mathcal{S}$ is of
class~$2$.

Now suppose that $\mathcal{O}$ contains no parallel pair and that three
of its blocks form a triangle. Any two of these three blocks meet in
exactly one point, which is non-zero. This gives three points
$p_1, p_2, p_3$. They are distinct, since otherwise the three blocks
would have a common point. Any two of them lie in one of the three
blocks, and this block is the line of $\AG(2,3)$ through them. Hence
the three points are not collinear, as the three blocks are distinct,
and no two of them are negatives of each other, as a line through two
such points passes through the origin. Thus $p_2$ and $p_3$ are
linearly independent over $\Z_3$, and we can write
$p_1 = \lambda p_2 + \mu p_3$ with $\lambda, \mu \in \Z_3$. Neither
$\lambda$ nor $\mu$ vanishes, as $p_1$ is not a multiple of $p_2$ or of
$p_3$, and $(\lambda, \mu) \ne (-1, -1)$, as three non-collinear points
have non-zero sum. Therefore
$(\lambda, \mu) \in \{(1, 1), (1, -1), (-1, 1)\}$, which means that one
of the three points is the sum of the other two. Renumbering the
points, we may assume that $p_1 = p_2 + p_3$.

The linear map in $\GL(2,3)$ sending $(p_2, p_3)$ to
$((-1, 1), (-1, -1))$ sends $p_1$ to $(1, 0)$. It is an automorphism of
$C(\Z_3 \times \Z_3)$ and maps the triangle onto the three blocks
\begin{gather*}
  \{(-1,0), (-1,1), (-1,-1)\}, \qquad
  \{(1,0), (-1,1), (0,-1)\}, \\
  \{(1,0), (0,1), (-1,-1)\}.
\end{gather*}
The other five blocks of $C(\Z_3 \times \Z_3)$ are carried onto
\begin{align*}
  B_1 &= \{(1,0), (1,1), (1,-1)\}, &
  B_2 &= \{(0,1), (1,1), (-1,1)\}, \\
  B_3 &= \{(0,-1), (1,-1), (-1,-1)\}, &
  B_4 &= \{(-1,0), (0,1), (1,-1)\}, \\
  B_5 &= \{(-1,0), (0,-1), (1,1)\}.
\end{align*}
The translation of $\AG(2,3)$ by $(1, 0)$ maps these five blocks onto
the first five lines listed at the end of the proof of
\citep[Theorem~3.2]{KMP+09}, which form a copy of $A_5$. The blocks
$B_1$, $B_4$ and $B_5$ are parallel to the three blocks of the
triangle, and $B_2$ is parallel to $B_3$. Since $\mathcal{O}$ contains
no parallel pair, it consists of the triangle alone or of the triangle
and one further block, which is carried onto $B_2$ or onto $B_3$. In
the first case $\mathcal{S}$ is isomorphic to $A_5$. In the second case
$\mathcal{S}$ is carried onto $\{B_1, B_3, B_4, B_5\}$ or onto
$\{B_1, B_2, B_4, B_5\}$. In the former set, $B_1$, $B_3$ and $B_4$
pass through $(1, -1)$, and $B_5$ meets them in the three points
$(1, 1)$, $(0, -1)$ and $(-1, 0)$. In the latter, $B_1$, $B_2$ and
$B_5$ pass through $(1, 1)$, and $B_4$ meets them in $(1, -1)$,
$(0, 1)$ and $(-1, 0)$. The three lines through a point of the Fano
plane and a fourth line are related in the same way, and they cover all
seven points. Hence $\mathcal{S}$ is isomorphic to $F_4$ in the second
case.

\begin{table}[ht]
\hypertarget{gp:tab:a5-homs}{}%
\centering
\small
\setlength{\tabcolsep}{4.8pt}
\caption{Three homomorphisms defined on the copy of $A_5$ with blocks
  $B_1, \dots, B_5$. The rows list the images of the eight points.}
\begin{tabular}{@{}ccccccccc@{}}
\toprule
point & $(1,1)$ & $(1,-1)$ & $(1,0)$ & $(0,1)$ & $(0,-1)$ & $(-1,0)$ & $(-1,1)$ & $(-1,-1)$ \\
\midrule
$C(\Z_4 \times \Z_2)$ & $(0,1)$ & $(2,1)$ & $(2,0)$ & $(1,0)$ & $(3,0)$ & $(1,1)$ & $(3,1)$ & $(3,1)$ \\
$C(\Z_{10})$          & $1$     & $5$     & $4$     & $2$     & $6$     & $3$     & $7$     & $9$     \\
$C(\Z_{11})$          & $1$     & $2$     & $8$     & $3$     & $4$     & $6$     & $7$     & $5$     \\
\bottomrule
\end{tabular}
\end{table}
\ifnum\value{table}=1\relax\else
  \PackageError{graph-puzzles}{Check references to tab:a5-homs}{}\fi

In both cases $\mathcal{S}$ contains a copy of $F_4$. As $F_4$ is of
class~$2$ \citep[Section~2]{KMP+09} and a homomorphism
$\mathcal{S} \to I$ would restrict to this copy, $\mathcal{S}$ is of
class~$2$. Finally, Table~\hyperlink{gp:tab:a5-homs}{1} lists homomorphisms from the
configuration with blocks $B_1, \dots, B_5$ to $C(\Z_4 \times \Z_2)$,
$C(\Z_{10})$ and $C(\Z_{11})$: in each row, the three values on each of
the five blocks are pairwise distinct and sum to zero in the target group. The first homomorphism sends
$(-1, 1)$ and $(-1, -1)$ to the same point $(3, 1)$ and exhibits
$C(\Z_4 \times \Z_2) \cong F_5$ as a quotient of $A_5$; the other two
are injective. Composed with the automorphism used above, the
restrictions of the three homomorphisms give homomorphisms from
$\mathcal{S}$.

We can now prove the four parts of the theorem. Suppose that
$\mathcal{O}$ contains no parallel pair. Then $\mathcal{O}$ has at most
one block from each parallel pair, so $|\mathcal{O}| \le 4$, and any
two blocks of $\mathcal{O}$ meet in exactly one point. If
$|\mathcal{O}| \le 2$, all blocks of $\mathcal{O}$ pass through a
common point. If $|\mathcal{O}| = 3$, the three blocks have a common
point or form a triangle. If $|\mathcal{O}| = 4$, the common point of
two blocks of $\mathcal{O}$ lies in only three blocks, so one of the
other two blocks of $\mathcal{O}$ misses it, and these three blocks
form a triangle. Thus all blocks of $\mathcal{O}$ pass through a common
point or $\mathcal{O}$ contains a triangle. Both cannot happen, since
three blocks through a common point do not form a triangle. By the
preceding paragraphs $\mathcal{S}$ is of class~$2$ in either case.
We saw at the beginning of the proof that $\mathcal{S}$ is of
class~$1$ if $\mathcal{O}$ contains a parallel pair. This gives
\textup{(i)}, and \textup{(ii)} follows. In \textup{(iv)} the set
$\mathcal{O}$ contains no parallel pair by \textup{(i)}, so its
assertions were proved above.

It remains to count. A set $\mathcal{O}$ without a parallel pair
contains at most one block from each of the four parallel pairs, which
gives $3^4 = 81$ sets and leaves $255 - 81 = 174$ sets with a parallel
pair. Among the $81$ sets there are the empty set, the $8$ single
blocks, the $28 - 4 = 24$ pairs of non-parallel blocks,
$4 \cdot 2^3 = 32$ sets of three blocks and $2^4 = 16$ sets of four
blocks. Of the $32$ sets of three blocks, $8$ consist of the three
blocks through a point, and the other $24$ are triangles.
\end{proof}

\begin{corollary}\label{cor:transfer}
Let $c$ be a proper $\Z_3 \times \Z_3$-colouring of a cubic graph $G$
that is not $3$-edge-colourable. Let $\mathcal{O}$ be the set of blocks
of $C(\Z_3 \times \Z_3)$ that are not the set of colours at any vertex
of $G$, and let $A$ be one of $\Z_4 \times \Z_2$, $\Z_{10}$ and
$\Z_{11}$. There is a mapping $\psi$ on the set of colours used by $c$
such that $\psi \circ c$ is a proper $A$-colouring of $G$ if and only
if $\mathcal{O}$ contains a triangle.
\end{corollary}

\begin{proof}
Let $\mathcal{S}$ be the subconfiguration formed by the other blocks,
those that do arise at vertices of $G$. A mapping $\psi$ as in the
statement is precisely a homomorphism $\mathcal{S} \to C(A)$.
Since $G$ is $\mathcal{S}$-colourable and not $3$-edge-colourable,
$\mathcal{S}$ is of class~$2$. By \cref{thm:subconfigs}\textup{(ii)},
either all blocks of $\mathcal{O}$ pass through a common point, and
then no homomorphism $\mathcal{S} \to C(A)$ exists by
part~\textup{(iii)}, or $\mathcal{O}$ contains a triangle, and then
such a homomorphism exists by part~\textup{(iv)}.
\end{proof}

The proof of \cref{thm:subconfigs} shows that the blocks outside a
triangle form a copy of $A_5$. Hence a cubic graph is $A_5$-colourable
if and only if it has a proper $\Z_3 \times \Z_3$-colouring that leaves
a triangle unused. Since $C(\Z_4 \times \Z_2)$ is isomorphic to $F_5$,
the case $A = \Z_4 \times \Z_2$ of \citep[Conjecture~3.2]{MRS05} is the
Five-Line Conjecture, and by \citep[Theorem~3.2]{KMP+09} it is
equivalent to the statement that every bridgeless cubic graph has a
proper $\Z_3 \times \Z_3$-colouring that leaves a triangle unused. The
construction in \cref{sec:proof} gives no control over the blocks that
the colouring leaves unused. The case $A = \Z_4 \times \Z_2$, and with
it the Five-Line Conjecture, is therefore left open here, as are the
cases $A = \Z_{10}$ and $A = \Z_{11}$, the Mitre Conjecture and the
conjectures on integer $6$-colourings and on integer $7$-colourings
\citep[Conjectures~6.4 and~6.5]{KMP+09}.

\Needspace{8\baselineskip}
\begingroup
\titlespacing*{\section}{0pt}{0.75\baselineskip}{0.3\baselineskip}
\fontsize{9.5}{11.4}\selectfont
\setlength{\bibsep}{1pt}

\endgroup
\end{document}